\documentclass[11pt,a4paper]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,enumitem,xcolor,microtype}
\usepackage[margin=2.6cm,headheight=14pt]{geometry}
\usepackage[colorlinks,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}\newcommand{\cG}{\mathcal G}
\newcommand{\GL}{\mathrm{GL}}\newcommand{\tr}{\mathrm{tr}}
\newcommand{\rb}{\bar r}
\newcommand{\F}{\mathbb F}\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathbb A}
\newcommand{\cO}{\mathcal O}
\newcommand{\eps}{\varepsilon}\newcommand{\ad}{\operatorname{ad}}
\newcommand{\Gal}{\operatorname{Gal}}\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\SL}{\mathrm{SL}}\newcommand{\SU}{\mathrm{SU}}
\newcommand{\HT}{\mathrm{HT}}\newcommand{\WD}{\mathrm{WD}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Nm}{\mathrm N}\newcommand{\ord}{\operatorname{ord}}
\hypersetup{pdftitle={Automorphy of GL2 x GLn over totally real fields}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.5em,itemsep=2pt}
\title[Tensor products over totally real fields]{Automorphy of $\GL_2\otimes\GL_n$ over totally real fields}
\author{Luis Dieulefait}
\address{Departament de Matem\`atiques i Inform\`atica, Universitat de Barcelona, Gran Via de les Corts Catalanes 585, 08007 Barcelona, Spain}
\email{ldieulefait@ub.edu}
\author{Nuno Freitas}
\address{Instituto de Ciencias Matem\'aticas (ICMAT-CSIC), C/ Nicol\'as Cabrera 13--15, 28049 Madrid, Spain}
\author{Josu P\'erez}
\address{Departament de Matem\`atiques i Inform\`atica, Universitat de Barcelona, Gran Via de les Corts Catalanes 585, 08007 Barcelona, Spain}
\email{josu.perez.zarra@ub.edu}
\date{2 January 2027}
\begin{document}
\begin{abstract}
We give an automorphy lifting argument in characteristic two for
conjugate self-dual representations of even dimension that are
semistable above two. Global reciprocity imposes an equation on the
determinants at the real places. Its quadratic term allows us to treat
the case in which all the residual forms are alternating. We deduce the
automorphy
of the tensor product of a Hilbert modular form and a regular
algebraic, cuspidal, polarized automorphic representation, whenever the
product is regular and irreducible, with no condition on the levels.
\end{abstract}
\maketitle

\section{Introduction}

Let $F$ be a totally real field. We use the normalization of
\cite[\S2.1]{BLGGT}, with $\HT(\eps_p)=-1$. A Hilbert modular form will
mean a cuspidal eigenform of weights $k_\tau\geq2$ of the same parity,
in a regular algebraic normalization. We write RACP for a regular
algebraic, cuspidal, polarized automorphic representation. Compatible
systems are taken over a common coefficient field. As in \cite{e}, we
fix a realization for each rational prime $p$, using the same embedding
for the two factors. By irreducibility of a system we mean absolute
irreducibility of these realizations for a set of primes of Dirichlet
density one. Regularity is required at each embedding.

\begin{theorem}\label{cond}
Let $\varphi$ be a Hilbert modular form over $F$ and let
$\Pi$ be a RACP automorphic representation of $\GL_n(\A_F)$. If the
system
\[
                        \rho(\varphi)\otimes r(\Pi)
\]
is regular and irreducible, then it is the system of a RACP automorphic
representation of $\GL_{2n}(\A_F)$.
\end{theorem}

No hypothesis is made on the level of $\varphi$ or of $\Pi$. For
$F=\Q$ this removes the restriction to odd level in the main theorem of
\cite{e}. The level of $\varphi$ enters the proof only in
Section~\ref{sale}, through a congruence in a large characteristic $b$
of good reduction: after a soluble base change the reduction modulo $b$
is trivial at every place of bad reduction, dyadic or not, and the
lifting theorem used at $b$ imposes no condition away from $b$.

The proof relies on two recent results. The first is
\cite[Theorem~1.1]{DF}, which gives potential diagonalizability for
every potentially crystalline representation. The second, used for
$2<p\leq 8n+2$, is the following implication of
\cite[Theorem~A.1]{e}, whose proof in the appendix of \cite{e} is
independent of the main theorem of that paper.
Let $E$ be a CM field with $\zeta_p\notin E$ and let $R,R',S$ be
$p$-adic representations that are automorphic, regular, polarized,
totally odd and potentially diagonalizable above $p$. Suppose that
$\bar R\simeq\bar R'$ with compatible polarizations and that both
products with $S$ are regular. If the images of $\bar R$, $\bar S$ and
$\bar R\otimes\bar S$ on $G_{E(\zeta_p)}$ are adequate$^+$, then the
automorphy of $R\otimes S$ is equivalent to that of $R'\otimes S$.
The case $p\mid\dim S$ is allowed.

After a soluble base change we join the given form to a CM form by
congruences. In the part of the chain constructed with the projectors
of \cite{b} all forms are special above two. Once the primes of the
chain are known, we modify the second factor by the method of
\cite{a,e}. In this way we obtain separated weights and sufficiently
large residual images at those primes.

The difficulty lies in the congruences modulo two. In the proof of
\cite[Proposition~2.21]{i} the hypothesis at infinity excludes a scalar
class from the dual Selmer group. We frame the real places as well and
keep both scalar classes. To compensate for the additional dimension we
use the image of $-1$ under reciprocity. The resulting equation is
imposed on the presentation ring before components are compared.
Sections~\ref{faltan} and~\ref{cross} are independent of these two
results.

\section{Lifting in characteristic two}\label{faltan}

Let $K$ be totally real of degree $h$ and let $L=K(i)$, with $i^2=-1$.
Suppose that $L/K$ is unramified at every finite place and that all
places above two split. We write $\eta=\delta_{L/K}$. Applying $\eta$
to the principal id\`ele $-1$ one sees that $h$ is even. We fix an even
integer $d\geq2$ and a finite set $T_f$ of finite places of $K$, split
in $L$, containing those of residue characteristic two. We put
$T=T_f\cup T_\infty$, with $T_\infty$ the set of real places, and
choose $\widetilde v\mid v$ in $L$ for $v\in T_f$.

We work over the ring of integers $\cO$ of a finite extension of
$\Q_2$, with residue field $k$. We enlarge the coefficients whenever
necessary. We use the extensions of \cite[\S2]{i} to
\[
 \cG_d=(\GL_d\times\mathbb G_m)\rtimes\langle\jmath\rangle,\qquad
 \jmath(B,u)\jmath^{-1}=(u\,{}^tB^{-1},u),\qquad \jmath^2=1.
\]
The multiplier $\nu((B,u)\jmath^a)=(-1)^a u$ is fixed equal to
$\eps_2^{1-d}\eta^d$. The preimage of the neutral component is $G_L$.
At a real place $v$ the image of a complex conjugation $c_v$ is
$(A_v,1)\jmath$, where $A_v$ is symmetric and invertible.

\begin{theorem}\label{lift}
Let $X,Y$ be representations of $G_L$ of dimension $d$ with extensions
as above, unramified outside $T$ and with the same polarized reduction
$\rb$. Suppose that the following conditions hold.
\begin{enumerate}
\item The matrix part of $\rb|_{G_L}$ is absolutely irreducible and its
image $H$ is adequate$^+$.
\item $X$ comes from a regular algebraic, conjugate self-dual, cuspidal
automorphic representation, unramified outside $T_f$, with vectors
fixed by an Iwahori subgroup at the places above two.
\item For $v\mid2$, the two representations at $\widetilde v$ are
semistable with the same labelled weights, distinct at each embedding.
Their points lie on a common geometric irreducible component of the
semistable framed local ring of those weights, with $2$ inverted.
\item For $v\in T_f$, $v\nmid2$, the two points lie on a common
geometric component of the unrestricted framed ring with $2$ inverted.
\end{enumerate}
Then $Y$ is automorphic of the same weight. No condition is imposed on
the residual symmetric forms at infinity.
\end{theorem}

\subsection{The number of generators}

We write $M=\ad\rb=\operatorname{Mat}_d(k)$ for the adjoint with fixed
multiplier. By adequate$^+$ we mean that
$H^1(H,k)=H^2(H,k)=H^1(H,M)=0$ and that the semisimple elements of $H$
span $M$ as a vector space. We take $k$ large enough to contain their
eigenvalues. The trace identifies $M$ with $M^\vee(1)$ in
characteristic two. We denote by $R_v$ the local ring of conditions
(iii) and (iv), taking in both cases the reduced $\cO$-torsion free
quotient before inverting $2$. At infinity $R_v$ is the power series
ring in the $d(d+1)/2$ independent entries of a symmetric matrix
lifting $\bar A_v$. We put
\[
 R_f=\widehat\bigotimes_{v\in T_f} R_v,\qquad
 R_{\rm loc}=\widehat\bigotimes_{v\in T} R_v
\]
over $\cO$. The global ring without framings will be $R$, and $R_Q^T$
will denote the global ring with framings at $T$ and Taylor--Wiles
conditions at $Q$, in the convention of
\cite[Definitions~2.6--2.9 and \S2.4]{i}. At each auxiliary prime we
choose an eigenvalue of the semisimple residual Frobenius and allow
scalar inertia on the corresponding summand. The eigenvalue is not
required to be simple.

\begin{lemma}\label{count}
There is $q\geq0$ such that, for every sufficiently large $N$, we can
choose $q$ Taylor--Wiles primes of level $N$ and a surjection
\[
 P:=R_{\rm loc}[[x_1,\ldots,x_g]]\longrightarrow R_Q^T,
                       \qquad g=q+|T|.
\]
\end{lemma}
\begin{proof}
For $v\in T$ let $\mu_v$ be the kernel of
$H^1(K_v,M)\to H^1(K_v,\operatorname{Lie}(\cG_d)_{\rb})$.
It is zero at the finite places, which are split. At infinity it is
spanned by the class of $c_v\mapsto I_d$, obtained by conjugation by
$(1,1+\epsilon)$ with $\epsilon^2=0$. Indeed, the second coordinate
gives the one-dimensional Lie quotient. The class is zero precisely
when $\bar A_v$ is alternating, since the coboundary equation is
equivalent to $Z+{}^t Z=\bar A_v$, with $Z=X\bar A_v$.
Let $D$ be the group of classes in $H^1(G_{K,T},M)$ orthogonal to
$\mu_v$ for all $v\in T$, where $G_{K,T}$ allows ramification at $T$.
Since $d$ is even, $\tr(I_d^2)=0$. Hence the scalar classes coming from
$\Gal(K(\zeta_{2^N})/K)$ belong to $D$, even if some $\mu_v$ is
nonzero.

Let $L_N=K(\zeta_{2^N})$. For $N$ large the group $\Gal(L_N/K)$ is the
product of a group of order two and a nontrivial cyclic group of
$2$-power order. Indeed, complex conjugation gives the first factor and
the real part of the tower has infinite group isomorphic to $\Z_2$. The
group $H$ has no quotient of order two and therefore does not change on
restriction to $G_{L_N}$. Since $M^{G_{L_N}}=kI_d$, inflation and
restriction give
\[
 \dim_k\ker\bigl(D\longrightarrow H^1(G_{L_N},M)\bigr)=2.
\]

We recall why all the other classes can be killed. Adequacy$^+$ gives
$H^1(H,M)=0$, and the semisimple elements of $H$ span $M$ as a vector
space. A class $\psi$ with nonzero restriction to $G_{L_N}$ is
therefore nonzero on the kernel of the matrix representation on that
group. If $\psi(\gamma)\ne0$ for $\gamma$ in that kernel, there is a
semisimple element with a spectral projector $e$ such that
$\tr(e\psi(\gamma))\ne0$, by nondegeneracy of the trace. We lift the
element to $\sigma\in G_{L_N}$. One of the evaluations at $\sigma$ and
at $\gamma\sigma$ has nonzero trace against $e$. By Chebotarev the
chosen evaluation can be realized at a Frobenius, choosing the place
above the prime of $K$. This prime splits in $L_N$, and the new dual
space is the kernel of that evaluation by the local computation of
\cite[Lemma~2.19]{i}. In particular its dimension drops by one, even if
the projector has even rank. The two scalar classes vanish at all these
Frobenius elements. Iterating we obtain $q=\dim_k D-2$ and final dual
dimension two.

We compute the relative tangent space with the complex of
\cite[\S2.2]{i}, taking $T$ with the infinite places included. Its
Euler characteristic is
\[
  \chi_{T\cup Q,T}=1-|T|-q .
\]
Indeed, in \cite[Lemma~2.13]{i} the global characteristic of $M$ is
$\sum_{v\mid\infty}(h^0(K_v,M)-d^2)$, equal to the sum of the local
ones. Each prime of $Q$ contributes $-1$, since the scalar inertia
character is added to the $d^2$ Frobenius parameters. Degree zero
vanishes because of the framings. By \cite[Lemma~2.15]{i} degrees two
and three have dimensions $2$ and $1$, respectively. Therefore
$h^1=2-1-\chi_{T\cup Q,T}=q+|T|$. We apply \cite[Lemma~2.12]{i}.
\end{proof}

\subsection{A reciprocity equation}

We denote by $A_v$ the universal symmetric matrices in the real
framings and put $D_\infty=\prod_{v\mid\infty}\det A_v$.

\begin{lemma}\label{square}
For each presentation as in Lemma~\ref{count} there is
$w_Q\in P^\times$ such that $D_\infty-w_Q^2$ belongs to the kernel.
\end{lemma}
\begin{proof}
For $A=R_Q^T$ the map
\[
 \cG_d(A)\longrightarrow A^\times/(A^\times)^2,\qquad
 (B,u)\jmath^a\longmapsto \det B\,u^{-d/2}\bmod (A^\times)^2
\]
is a homomorphism, since $\jmath$ inverts the character of the neutral
component. We use the coordinate $u=(-1)^a\nu$, which gives $\det A_v$
at $c_v$. The class is invariant under changes of framing.

We compose with a universal representative. The group of squares is
closed by compactness, so we can apply global reciprocity to the
principal id\`ele $-1$. At $T_f\cup Q$ we have $i\in K_v$ by splitting
in $L=K(i)$. At the remaining finite places the character is
unramified. Only the real places contribute. Thus the image of
$D_\infty$ is a square in $A^\times$, and it suffices to lift a square
root to $P$.
\end{proof}

\begin{lemma}\label{domain}
Let $B$ be a complete noetherian local domain with residue field $k$.
Let $P_B$ be the power series ring over $B$ in the independent entries
of the symmetric perturbations of the $\bar A_v$ and in finitely many
additional variables. If $w\in P_B^\times$ and $f=D_\infty-w^2$ is not
a unit, then $P_B/(f)$ is a domain of dimension $\dim P_B-1$.
\end{lemma}
\begin{proof}
We reduce modulo the maximal ideal of $B$. If some $\bar A_v$ is not
alternating, the differential of the determinant on symmetric matrices
is nonzero. Indeed, up to a scalar it is
$Z\mapsto\tr(\bar A_v^{-1}Z)$, and the inverse is congruent to the
original form. Since the differential of $\bar w^2$ is zero, we can
eliminate a variable.

Suppose that all the $\bar A_v$ are alternating. The linear term
vanishes. We compute the polar form of the quadratic term in the
diagonal directions $Z_v=\operatorname{diag}(z_{vi})$ and
$Y_v=\operatorname{diag}(y_{vi})$. Dividing by the residual value of
$D_\infty$ we obtain
\[
 \sum_v\tr(\bar A_v^{-1} Z_v\bar A_v^{-1}Y_v)
   =\sum_v\sum_{i,j}(\bar A_v^{-1})_{ij}^{\,2}\,z_{vi}y_{vj}.
\]
Indeed, in $\det(1+sU+tV)$ the coefficient of $st$ is
$\tr U\tr V-\tr(UV)$. Here the individual traces vanish and squares do
not contribute. Each block on the right is invertible by Frobenius. The
rank of the polar form is therefore at least $hd\geq4$, whereas for a
product of two linear forms it is at most two. The initial form is
geometrically irreducible. Passing to the graded ring, the closed fibre
is integral even after extending $k$.

We choose as last variable a direction in which the quadratic form does
not vanish, which is possible over $k$ because the polar form is
nonzero. By Weierstrass preparation the quotient is $C[X]/(G)$, where
$C=B[[\mathbf Y]]$ collects the remaining variables and $G$ is monic of
degree two, with reduction $X^2$ modulo $\mathfrak m_C$. If $G$ split
over $\operatorname{Frac} C$, its roots would belong to
$\widetilde B[[\mathbf Y]]$, where $\widetilde B$ is the normalization
of $B$. Indeed, this ring is normal and contains $C$. The normalization
is finite by excellence and local by completeness. Reducing modulo
$\mathfrak m_{\widetilde B}$ we would obtain two non-invertible linear
factors in the closed fibre after extending $k$, a contradiction.
Freeness over $C$ now gives integrality and the dimension.
\end{proof}

\subsection{The support}

\begin{proof}[Proof of Theorem~\ref{lift}]
We follow the argument of \cite[Theorem~4.2 and Corollary~4.3]{i}. We
take the unitary group that is definite at infinity and quasi-split at
the finite places. The condition $4\mid dh$ holds. If necessary we add
an auxiliary split place of odd characteristic, of sufficiently small
level, where both representations are unramified. At such a place they
belong to the same component, by the space of unramified Frobenius
matrices. The transfer to the unitary group is made as in
\cite[Corollary~4.3]{i}. At the dyadic places we take Iwahori level,
and at the other places of $T_f$ a level admitting the given
automorphic vector. Outside $T_f$ we take hyperspecial level.

Let $\mathfrak m$ be the maximal ideal defined by the reduction and
$H_0$ the localized module of algebraic forms of the given weight.
Theorem~4.1 of \cite{i} gives the extended representation over the
localized Hecke algebra. That theorem allows Iwahori level at two. The
hypothesis of hyperspecial level at two is introduced afterwards, in
the preparation of Theorem~4.2 of \emph{loc.\ cit.} Since the reduction
is absolutely irreducible, all transfers contributing after
localization are cuspidal. By \cite[Theorem~1.1]{Car}, Iwahori-fixed
vectors give trivial inertial type, so the representations are
semistable with the fixed weights. The Hecke algebra is reduced and
$\cO$-torsion free, hence the action factors through the indicated
local quotients.

The semistable ring at $\widetilde v\mid2$ has relative dimension
$d^2+[K_v:\Q_2]d(d-1)/2$. The automorphic point is smooth on the
generic fibre by \cite[Theorem~3.3.3 and Corollary~3.3.5]{BG}. Indeed,
genericity of the local parameter implies
$\operatorname{Hom}_{\WD}(D,D(1))=0$ for its Frobenius-semisimplified
Weil--Deligne parameter $D$ by \cite[Lemma~1.1.3]{All}. A morphism
before semisimplification also intertwines the semisimple parts. At the
odd places the relative dimension is $d^2$, and the same uniqueness of
the component through the automorphic point holds by
\cite[Lemma~1.3.2]{BLGGT}. We enlarge the coefficients from the start
so that the quotients by minimal primes are geometrically integral.
Indeed, for each component domain, the algebraic closure of the
coefficient field in its fraction field is finite. It is contained in
the normalization with $2$ inverted and injects into the field of a
closed point, which is finite by \cite[Lemma~3.3(1)]{BLGHT} and
finiteness of the normalization. It suffices to include the normal
closures of these fields, since in characteristic zero the remaining
extensions are regular. By \cite[Lemma~3.3(2),(3),(5)]{BLGHT}, the
components of $R_f$ are the completed products of local components and
\[
 \dim R_f=1+|T_f|d^2+h\,d(d-1)/2,\qquad
 \dim R_{\rm loc}=1+|T|d^2 .
\]

For $\Delta_Q=\prod_{v\in Q} k(v)^\times(2)$, with $(2)$ the maximal
quotient of $2$-power order, the levels and projectors of
\cite[proof of Theorem~4.2]{i} give a module $H_Q$ over the global ring
$R_Q$ without framings, free over $\cO[\Delta_Q]$ and with
specialization $H_0$ under the augmentation. Indeed, the auxiliary
level makes the action on the fibres of the covering free and the
projectors give direct summands. The comparison of invariants and the
identification of the action of $\Delta_Q$ with scalar inertia on the
chosen summand are local at $Q$, by
\cite[\S5 and proof of Theorem~6.8]{Tho12}. The Iwahori subgroup and
the weight lattice are kept fixed above two, where the action remains
semistable by the preceding argument.

By \cite[Lemma~2.11]{i}, the framings introduce $e=(d^2+1)|T|-1$
variables. We take
\[
 S_\infty=\cO[[\Z_2^q]][[y_1,\ldots,y_e]],\qquad
            \dim S_\infty=q+(d^2+1)|T|=\dim P-1 .
\]
We choose universal representatives compatible with killing the
ramification at $Q$. Thus we may take $R_Q^T=R_Q[[\mathbf y]]$, where
$\mathbf y=(y_1,\ldots,y_e)$. We write
\[
 S_Q=\cO[\Delta_Q][[\mathbf y]],\qquad H_Q^T=H_Q[[\mathbf y]] .
\]
The augmentation of $S_Q$ kills $\mathbf y$ and imposes trivial inertia
at $Q$, so that $R_Q^T\otimes_{S_Q}\cO=R$. We choose generators of the
factors of $\Delta_Q$ and a basis of $H_Q^T$ over $S_Q$ lifting a fixed
basis of $H_0$ of rank $r$. We lift $S_\infty\to S_Q\to R_Q^T$ to $P$
by formal smoothness.

We patch simultaneously
\[
 S_\infty\longrightarrow P,\qquad
 P\longrightarrow\operatorname{Mat}_r(S_Q),\qquad
 P\twoheadrightarrow R_Q^T\twoheadrightarrow R,\qquad w_Q\in P^\times.
\]
Indeed, for each $j$ the quotients of $S_Q$ and $S_\infty$ by the
$j$th power of the maximal ideal coincide for $N$ large, since $2^N$
divides the order of each factor of $\Delta_Q$. Moreover
$\mathfrak m_P^r H_Q^T\subset\mathfrak m_{S_Q} H_Q^T$ by the length of
the reduction. At each truncation there are therefore only finitely
many data. A diagonal extraction gives a module $H_\infty=S_\infty^r$
with an action of $P$ extending the scalar action, a surjection
$P\to R$ compatible with the augmentation, and a unit $w\in P$.
Surjectivity is checked on cotangent spaces. The specialization is
$H_\infty\otimes_{S_\infty}\cO=H_0$ as modules over $P$, and the map to
$R$ preserves the chosen local framings.

The equation of Lemma~\ref{square} vanishes in $R_Q^T$ at each level.
Thus, with the \emph{same} limit root,
\[
    D_\infty-w^2\in\operatorname{Ann}_P H_\infty\cap\ker(P\to R).
\]
This places the point of $Y$ on the hypersurface even before its
automorphy is known.

Let $P'=P/(D_\infty-w^2)$. For each minimal prime $\mathfrak p$ of
$R_f$, Lemma~\ref{domain} with $B=R_f/\mathfrak p$ shows that
$P'/\mathfrak pP'$ is a domain of dimension $\dim S_\infty$. These
quotients cover the spectrum and are faithfully flat over their
respective bases by the same Weierstrass preparation. Therefore
$\mathfrak pP'\cap R_f=\mathfrak p$. None of these primes contains
another, and so we obtain all the components. Since $H_\infty$ is
finite free over $S_\infty$, its parameters form a regular sequence on
$H_\infty$. The depth over $P'$ is $\dim P'$ and the support is a union
of components.

The point of $X$ is in the support by specialization to $H_0$. By
smoothness at each finite place a single component of $R_f$ passes
through it and, by the above, a single component of $P'$. Hypotheses
(iii) and (iv) place $Y$ on that same component. Changes of framing
congruent to the identity preserve the local components by the argument
of \cite[Lemma~1.2.2]{BLGGT}. Finally
\[
  H_\infty\otimes_{P',Y}\overline{\Q}_2
     = H_0\otimes_{R,Y}\overline{\Q}_2\ne0.
\]
The corresponding system of eigenvalues gives the automorphy of $Y$ as
in \cite[Corollary~4.3]{i}.
\end{proof}

\section{Dyadic congruences of special type}\label{cross}

Let $B$ be totally real and let $E/B$ be a CM extension, with all
dyadic places split over $E^+$. Let $g,g'$ be Hilbert modular forms
over $B$ of parallel weight two and trivial central character, of
Steinberg type with unramified twist at each dyadic place and with
finite inertia at the other places. Let $S$ be the system of a RACP
representation of dimension $m$ over $E$, unramified above two. We
write $R=\rho_2(g)|_{G_E}$, $R'=\rho_2(g')|_{G_E}$ and $S_2$ for the
dyadic realization of the second factor.

\begin{proposition}\label{edge}
Suppose that $\bar R\simeq\bar R'$, that $R\otimes S_2$ and
$R'\otimes S_2$ are regular, and that the residual image of the product
contains a perfect, absolutely irreducible, adequate$^+$ normal
subgroup of odd index. Then
\[
 R\otimes S_2\text{ is automorphic over }E
 \quad\Longleftrightarrow\quad
 R'\otimes S_2\text{ is automorphic over }E .
\]
\end{proposition}
\begin{proof}
Residual irreducibility of the product implies that of the factors.
Thus the residual identification holds on the global lattices, which we
fix from now on. Since $\det R=\det R'=\eps_2^{-1}$, both products
admit the same totally odd multiplier. In the CM convention, for two
odd multipliers $\mu_1,\mu_2$ that of the product is
$\delta_{E/E^+}\mu_1\mu_2$. The residual polarization is unique up to
scalar by irreducibility. Hence we can identify the residual
extensions, using the second coordinate of $\cG_{2m}^0$ to adjust the
scalar.

We put $d=2m$. By \cite[Lemmas~2.2.1 and A.2.5(1)]{BLGGT} we can make
one and the same algebraic twist taking the common multiplier $\mu$ to
$\eps_2^{1-d}\delta_{E/E^+}^{d}$. Indeed, the quotient of the latter by
$\mu$ is totally even. At each pair above two we prescribe on one side
its restriction to inertia and on the other the trivial character. If
$\lambda$ is the quotient, we thus obtain a character $\tau$ with
$\tau\tau^c=\lambda|_{G_E}$. Its transfer and $\lambda$ agree on $G_E$
and at a complex conjugation, hence are equal. Automorphy with this
normalization gives a conjugate self-dual representation by
multiplicity one.

We pass first to $E(i)$ and then to $L=K(i)$, with $K/E(i)^+$ totally
real, soluble and Galois. By \cite[Lemma~A.2.1]{BLGGT} we arrange that
all places above two and all places of ramification split in $L/K$,
including $i$ in the local extensions. There is no finite ramification
in $L/K$. At the relevant odd places we make $R,R'$ unramified and
trivialize their local reductions. We need no inertial condition on
$S_2$ there. At the dyadic places we trivialize the local reductions of
$R,R'$ on the global lattices, remove the unramified quadratic twists
of Steinberg and make the auxiliary twist crystalline. It suffices to
take local normal closures of the necessary extensions on both sides of
each pair. The factor $S_2$ is already crystalline above two.

The perfect subgroup of the hypothesis persists on restriction at each
soluble step. The residual twist is a scalar of odd order, so the
twisted image still contains that subgroup with odd index (take
commutators). Adequacy$^+$ is preserved by \cite[Lemma~2.10]{a}. In
particular irreducibility is preserved. By soluble base change the
automorphic side remains cuspidal. The trivial inertial type of its
parameter at two ensures an Iwahori-fixed vector by local-global
compatibility.

We check the components in the framings coming from the global
identification. At a relevant odd place, the Frobenius matrices of the
first factors are congruent to the identity. We interpolate linearly
between them in $\cO\langle t\rangle$, the ring of restricted power
series, and obtain unramified representations. Indeed, all the matrices
reduce to the identity and their powers of exponent $2^j$ converge
uniformly to it.

At a dyadic place we use for a moment the duals of the first factors.
Each has, in an integral basis, the form
\[
              \begin{pmatrix}\eps_2&z\\0&1\end{pmatrix}.
\]
In weight two this follows from the line $\ker N$ and weak
admissibility. Before removing the twist, the slopes are $-1,0$ in this
convention. The slope of the line is $-1$ and its weights are at least
$-1$. The admissibility inequality forces equality at each embedding.
The line descends to the representation, and its intersection with the
lattice is saturated. The remaining unramified characters are equal up
to the cyclotomic factor by the monodromy relation, and their square is
trivial by the determinant.

The cocycles $z_0,z_1$ of the two representations in those bases take
values in the maximal ideal of $\cO$, since both local reductions are
trivial. We use the family
\[
  U\begin{pmatrix}\eps_2&(1-t)z_0+tz_1\\0&1\end{pmatrix}U^{-1},
  \qquad
  \mathcal A=\cO\langle t,U_{11},U_{12},U_{21},U_{22},s\rangle/
                 (s\det U-1).
\]
The endpoints are obtained by taking $t=0,1$ and, in each case, the
change of basis to the original framing. Every integral specialization
is semistable, since the semistable classes form a subspace of
$H^1(K_v,\overline{\Q}_2(1))$. The weights are the same even where the
monodromy vanishes. We dualize again.

In both cases we tensor with the fixed factor, including the twist. The
reduction is constant even as $U$ varies. Modulo each power of the
uniformizer the Galois image is finite by compactness. Its entries
generate over $\cO$ a local artinian subalgebra, since they are
constant modulo a nilpotent ideal. We apply the universal property of
the framed ring to these subalgebras and pass to the limit. At two the
map factors through the semistable quotient, since its equations vanish
at all integral points over finite extensions. These are dense and the
algebra is geometrically integral, as one sees by reduction to
$k[t,U_{ij},1/\det U]$. In the same way the disc is used at the odd
places. The image of each family is therefore contained in a single
component, which proves the local condition.

Theorem~\ref{lift} applies in either direction. We undo the base change
by \cite[Lemma~2.2.2]{BLGGT}, and the twist.
\end{proof}

\section{The Hilbert modular forms}\label{sale}

We shall suppose that $\varphi$ has no complex multiplication. We
construct the chain before modifying the second factor. Let $M_0/F$ be
a finite Galois extension that we wish to avoid. We can work in a tower
of totally real soluble Galois extensions, imposing at each step
disjointness from the compositum of the current field with $M_0$. For a
residual representation that we wish to preserve together with its
cyclotomic restriction, we add to the fields to be avoided the residual
field and the corresponding field of roots of unity.

\subsection{Weight two and level away from two}

As a starting point with complex multiplication we take over $F$ the
form $g_0$ attached to the curve $y^2=x^3-x$, by induction of the
character of $\Q(i)$ transported to $F(i)$ by the norm. Its weights are
$0,1$ and its determinant is $\eps^{-1}$ in our convention. We choose
an arbitrarily large odd prime $b$, of good reduction for both forms,
unramified in $F$ and split in $\Q(i)$. For $\varphi$ we require the
residual image to contain $\SL_2(\F_b)$, which is possible by
\cite[Corollary~2.3]{DD}. For $g_0$ the residual image has order prime
to $b$ and is irreducible on $F(\zeta_b)$. Indeed, total ramification
at $b$ gives $F(i)\not\subset F(\zeta_b)$. The projective image
contains rotations of order $b-1$ by the ordinary inertia at $b$. On
restriction to the cyclotomic kernel it keeps their squares, by
commutators, and a reflection, by disjointness. We take $b>4m+2$ with
$m=2n$.

To use \cite[Theorem~3.2.2]{BD} we pass to the duals of both
representations. By means of \cite[Lemma~A.2.1]{BLGGT} we make the two
local reductions trivial at the places above $2b$ and at all places of
bad reduction. We include $\zeta_b$ locally at these places. We
preserve the global images indicated above.

For the first dual $\sigma$ the character
$\psi=\bar\eps_b/\det\bar\sigma$ is now totally even and unramified at
every finite place. It has a square root with values in
$\overline{\F}_b^\times$. Indeed, for $s=\ord(\psi)$ the obstruction to
lifting through the squaring map $\mu_{2s}\to\mu_s$ with trivial action
belongs to $H^2(G,\mu_2)$ for the current absolute Galois group. It
vanishes locally, taking at each finite place a root of the value at
Frobenius, and hence globally by Brauer--Hasse--Noether. We twist by
the Teichm\"uller lift of that root. We repeat the preceding base
change including the twist, the new places of ramification and the two
original reductions. The second dual already has cyclotomic
determinant.

We now apply \cite[Theorem~3.2.2]{BD} with determinant $\eps_b$ to both
reductions, which are modular by base change and twisting. At the
places above $b$ we take $\eps_b\oplus1$ and the cyclotomic line. At
each dyadic place we take the Tate curve of parameter $\varpi_v^b$,
with $\varpi_v$ a uniformizer. Its residual class is zero and its
monodromy is not. The required line is again the cyclotomic one. At the
other places under consideration we take the unramified lift
$\eps_b\oplus1$. All these lifts have the required actual local
reduction. On dualizing back we obtain two forms of parallel weight
two, trivial central character, special at all places above two and
unramified away from two. Both are non-CM because of the special type.
We have obtained a congruence modulo $b$ from each end, allowing the
finite twist indicated.

A last totally real quadratic extension, disjoint from the fields to be
avoided and split at the dyadic places, makes the absolute degree and
the number of dyadic places even. We denote by $B$ the resulting field
and by $u_1,u_2$ the forms obtained.

\subsection{The graph without exceptional places}

\begin{proposition}\label{graph}
There is a chain of congruences joining $u_1$ and $u_2$ over $B$ with
the following properties.
\begin{enumerate}
\item All forms have parallel weight two, trivial central character,
special type that is unramified apart from the monodromy at the dyadic
places, and finite inertia at the odd places.
\item For each congruence modulo $p$, the common residual image on
$G_{B(\zeta_p)}$ is absolutely irreducible. For $p\leq 4m+2$, with
$m=2n$, it contains an adequate$^+$ normal subgroup $\SL_2(\F_{p^r})$
of index prime to $p$. For $p=2$ the image is this group itself.
\end{enumerate}
\end{proposition}
\begin{proof}
We give the specialization of \cite[\S\S5--7]{b} that we need. The
auxiliary set of places of free level of \emph{loc.\ cit.} can be taken
empty. The norm quotient is then
\[
           \A_{B,f}^{\times}/
        \bigl(B_{>0}^{\times}\A_{B,f}^{\times 2}
                          \widehat{\cO}_B^{\times}\bigr)
             =\mathrm{Cl}^+(B)/\mathrm{Cl}^+(B)^2.
\]
We fix a nonempty finite set $W$ of odd places whose classes generate
it, allowing an arbitrary place if the quotient is trivial. Let $M$ be
the compositum over $B$ of the fields $B(\zeta_p)$ for the primes $p$
that satisfy $p\leq 4m+2$ or ramify in $B$, and of all quadratic
extensions unramified outside infinity and the primes above rational
primes $\leq4m+2$. It is abelian and finite by finiteness of the class
group and of the units modulo squares. It contains $B(i)$.

We insert successively into both forms the same two tame dihedral
types. For each we choose a place $\mathfrak q_j$ of degree one outside
$W$, of prime norm $Q_j>4m+2$ unramified in $B$, and a prime order of
inertia $t_j$. We ask that the four primes be distinct, that
$\mathfrak q_j$ split in $M$ and that $Q_j\equiv-1\pmod{t_j}$. At the
second step we add $B(\zeta_{Q_1})$ to $M$. Thus
$(Q_1/Q_2)=(Q_2/Q_1)=1$ by quadratic reciprocity. We require
\[
       t_j>\max\{2[B:\Q]+1,\,4m+2,\,1+\max_{v\in W}\Nm v\},
\]
and we shall be free to increase this bound.

We explain the simultaneous choice of \cite[Lemma~5.1]{b}. At each step
we choose $t=t_j$ large, unramified in $M$, of good reduction and
totally split in the two current coefficient fields. On $B(\zeta_t)$
the two images are $\SL_2(\F_t)$ by \cite[Corollary~2.3]{DD}, the
determinant and perfectness. The joint projective image is perfect,
since by Goursat it is the product of two simple groups or the graph of
an isomorphism. Hence it is preserved on $M(\zeta_t)$.

Let $c$ be a complex conjugation. By total ramification at $t$ there is
$\sigma\in G_M$ with $\bar\eps_t(\sigma)=-1$. The projective image of
$\sigma^{-1}c$ is realized in $G_{M(\zeta_t)}$. Multiplying $\sigma$ by
that element we achieve the projective image of $c$ in both coordinates
and therefore trace zero. Chebotarev gives the required place, since
places of degree greater than one have density zero. The residual
Frobenius of each dual has eigenvalues $1,-1$. With one and the same
identification of the coefficients for both forms we prescribe on
inertia $\theta,\theta^{-1}$ of order $t$ and on arithmetic Frobenius
$\left(\begin{smallmatrix}0&-Q_j\\1&0\end{smallmatrix}\right)$. This is
a lift of the unramified reduction with cyclotomic determinant. We
apply \cite[Theorem~3.2.2]{BD} in characteristic $t$, keeping the
earlier types. At the places above $t$ and at the special ones we use
the existing lifts with their ordinarity condition and, where required,
their line. The types are transported with the same embedding in both
forms. In this way the prescribed characters coincide, up to inversion,
and not only their orders. These congruences already have property (ii)
by the choice of $t$.

Consider any form of the types obtained without additional level. For
each $p$ we can take $j$ with $p\notin\{Q_j,t_j\}$. At $\mathfrak q_j$
the inertia has two distinct lines, which Frobenius interchanges. This
proves absolute irreducibility and gives a projective element of order
$t_j$.

If the restriction to $B(\zeta_p)$ were reducible, by normality it
would fix the two inertial lines. Indeed, the inertia at
$\mathfrak q_j$ lies in the cyclotomic kernel. The permutation of these
lines would give a quadratic character of the cyclotomic group with
value $-1$ at the Frobenius of $\mathfrak q_j$.
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
\item For $p\leq4m+2$ or ramified in $B$, this contradicts the
splitting in $M$.
\item For $p=Q_{3-j}$, it contradicts the Legendre symbols above, since
$B(\zeta_p)/B$ has degree $p-1$.
\item Otherwise, $p>5$ is unramified in $B$ and prime to the level. The
character of the dihedral image would be unramified above $p$ by
\cite[Proposition~2.2(iii)]{DD}, but every nontrivial subextension of
$B(\zeta_p)/B$ is totally ramified there.
\end{itemize}

For $p\leq4m+2$ a dihedral image would give a quadratic character
unramified outside the places above $2p$ and infinity, which is
impossible by the choice of $M$. Indeed, both auxiliary inertia groups
have odd order different from $p$, and the Frobenius at each of these
places interchanges the lines. The order $t_j$ also excludes the
exceptional projective images. By Dickson's classification the
projective image over $B$ is $\mathrm{PSL}_2(\F_{p^r})$ or
$\mathrm{PGL}_2(\F_{p^r})$. Since $t_j\mid p^{2r}-1$ and we are dealing
with a finite set of $p$, we can impose in advance that $r$ be large
enough for \cite[Theorem~2.8]{a}. The derived group of the linear image
is then $\SL_2(\F_{p^r})$, which is preserved on restriction to the
cyclotomic field. The index is prime to $p$ by the order of the scalar
centre and the projective quotient, of order at most two and trivial if
$p=2$. In this last case the determinant is trivial and there are no
further scalars.

It remains to join the modified forms. The quaternion algebra over $B$
ramified exactly at the real places, the dyadic places and the two
auxiliary ones exists by the parity imposed. We take units of maximal
orders at every finite place and trivial central character. At the two
auxiliary places we use the characters of the residual units of orders
$t_j$ given by the local Jacquet--Langlands correspondence, and at the
other places the trivial character. At the division places above two
this gives exactly the unramified twists of Steinberg. The auxiliary
characters exclude the representations that factor through the norm.

Each double coset modulo the centre gives a coordinate, since a
stabilizer acting nontrivially would have an element of projective
order $t_j$. The quotient of its eigenvalues would be a primitive root
of that order in an extension of $B$ of degree at most two. The
coordinate graph for the operators $T_v$, $v\in W$, is connected before
inserting the characters. Indeed, by the Cartan decomposition the moves
allow all local factors at $W$. Given two classes, we adjust the
quotient of their norms by these factors, a scalar, the units and a
global norm, using the quotient above and the Hasse--Schilling theorem.
Strong approximation for the norm one group away from $W$ then
identifies the classes up to these allowed factors. Here one uses that
the norms of the maximal units are all the local units, even at the
division places. Each nonempty entry is now a sum of at most $\Nm v+1$
roots of unity of order dividing $t_1t_2$. It cannot vanish. Grouping
by the part of order $t_1$, all the coefficients would have to coincide
over $\Q(\zeta_{t_2})$, and one of them is zero. The argument is
repeated for $t_2$.

The spherical operators away from the division places commute, are
integral and, at each embedding, self-adjoint for the diagonal metric
of the measures of the classes. Indeed, the conjugate characters remain
unitary and the centre acts trivially. By \cite[Theorem~2]{b} the graph
of individual eigensystems in a common normal field is connected. The
congruences identify the reductions by Chebotarev and Brauer--Nesbitt,
with common determinant. Finally we undo the insertions at the second
end.
\end{proof}

\section{The second factor}\label{large}

Write $A=\rho(\varphi)\otimes r(\Pi)$ and suppose $n\geq2$. We fix
$m=2n$. We first choose a realization of $A$ with absolutely
irreducible reduction, by \cite[Proposition~5.3.2]{BLGGT}. For $M_0$ in
Section~\ref{sale} we take the field of this reduction. Thus $A$
remains irreducible over $B$ in that realization.

In fact $A|_{G_B}$ is irreducible in density one. We refine the soluble
tower into cyclic steps of prime degree. If at one of them an
irreducible realization became reducible, it would admit a self-twist
by a nontrivial character of the step, by Clifford theory. The equality
of traces at the unramified places would be transported to the
realization just fixed. There it contradicts irreducibility after
restriction, since an intertwining operator would be scalar on the
subgroup. We apply this argument successively. In particular, $\Pi_B$
is cuspidal by soluble base change.

We choose a chain as in Proposition~\ref{graph} with the congruences
modulo $b$ added at the two ends. For each edge we fix a prime of the
common coefficient field giving the congruence. Let $C$ be larger than
all the rational primes so obtained, than $4m+4$, than the
characteristics of bad reduction of the forms and than all the
differences of weights of $\rho(\varphi)$. Let $M_1/B$ be a finite
Galois extension containing $B(i)$, the cyclotomic extensions
$B(\zeta_p)$ for $p\leq C$ and the fields of all the two-dimensional
residual representations used in those congruences, including the
twists.

\begin{proposition}\label{second}
There are a soluble Galois CM extension $E/B$, disjoint from $M_1$ over
$B$, and a RACP representation $\Sigma$ of $\GL_m(\A_E)$ with the
following properties.
\begin{enumerate}
\item The dyadic places split in $E/E^+$ and $\Sigma$ is unramified
above every rational prime $\leq C$.
\item The labelled weights of $S=r(\Sigma)$ are $0,a,\ldots,(m-1)a$ at
each embedding, with $a>2C$.
\item For each prime of the chain, including two, the image of
$\bar S_p$ on $G_{E(\zeta_p)}$ contains a normal subgroup $J_p$ equal,
in a suitable basis, to $\SL_m(\F_{p^j})$ or $\SU_m(\F_{p^j})$,
adequate$^+$ and of index prime to $p$. The joint image with the
reduction of the first factor contains $1\times J_p$.
\item The automorphy of $\rho(\varphi)|_{G_E}\otimes S$ implies that of
$A$ over $F$.
\end{enumerate}
\end{proposition}

\begin{proof}
The construction has two steps. First we double the rank in order to
separate the weights by induction, and prescribe enough types to obtain
a large image at a prime $t$. Then we use that image to impose at a
single place a type that controls simultaneously all the
characteristics of the chain. We follow \cite[\S5]{a} and
\cite[\S2, construction of the auxiliary factor]{e}. In particular the
normalizer in characteristic two has to be controlled.

\smallskip\noindent\emph{Doubling.}
Let $c$ be an even integer larger than the range of the weights of $A$
at each embedding. We choose $\ell>C$ unramified in $B$, of good
reduction, with $\ell-1>4nc$ and with $\bar A_\ell$ absolutely
irreducible on $B(\zeta_\ell)$ by \cite[Proposition~5.3.2]{BLGGT}. Let
$D_0$ be an imaginary quadratic field with units $\{\pm1\}$, split at
$\ell$, such that $D=BD_0$ is disjoint over $B$ from the compositum of
$B(\zeta_\ell)$ and the residual fields of both factors. We take by the
norm on $D$ a character $\theta$ of $D_0$ of weights $0,c$ and
conductor one. It exists because the $c$th power is trivial on the
units and the character of the principal ideals extends by taking
roots.

We put $V=r(\Pi_B)\otimes\Ind_{G_D}^{G_B}\theta$. For $U=r(\Pi_B)$ or
$A|_{G_B}$ we have
\[
 U\otimes\Ind_{G_D}^{G_B}\theta
       \simeq\Ind_{G_D}^{G_B}(U|_{G_D}\otimes\theta).
\]
The induction is regular by the choice of $c$ and polarized by the
product. It is residually irreducible on $B(\zeta_\ell)$. Indeed,
$\bar U_\ell$ remains irreducible on $D(\zeta_\ell)$. If $\iota$ is a
complex conjugation, the quotient $\bar\theta/\bar\theta^\iota$ on an
inertia group above $\ell$ is $\bar\eps_\ell^{\pm c}$. Evaluating at
$x\iota x^{-1}\iota^{-1}$ for $x$ in that inertia group one obtains
$\bar\eps_\ell(x)^{\pm2c}$. This commutator fixes $D(\zeta_\ell)$, and
the order obtained for a cyclotomic generator is larger than $2n$. The
determinants of the two twists differ by the power $\dim U$ of that
quotient, which remains nontrivial on $D(\zeta_\ell)$.

Quadratic automorphic induction \cite[Ch.~III, \S6]{AC} gives the
automorphy of $V$. In the normalization of \cite[Lemma~2.2.4]{BLGGT},
before inducing a system of rank $r$ in degree two one twists the
automorphic representation by $|\det|^{r/2}$, as one sees by
compatibility at the unramified places. Conversely, if
$\rho(\varphi)|_{G_B}\otimes V$ is automorphic, the same lemma gives
the automorphy of $A|_{G_D}\otimes\theta$. For this we choose the odd
multiplier, multiplying if necessary by the self-twist $\delta_{D/B}$.
One removes $\theta$ and descends to $B$ and then to $F$. In passing
from a totally real field to a CM field the multiplier is taken odd by
adjusting the sign by the character of the CM extension. This
adjustment disappears over the CM field. For the descent cyclic descent
suffices, since the irreducible extensions of the restriction differ by
characters of the cyclic group. The initial polarization is recovered
by multiplicity one.

\smallskip\noindent\emph{Weights and auxiliary types.}
Let $P_1$ be the compositum of $M_1$, $D$, $B(\zeta_\ell)$ and the
residual fields at $\ell$ of the preceding factors. We choose an
imaginary quadratic field $J_0$ disjoint from $P_1$, split at $2$, at
$\ell$ and at the bad primes of $V$ and of its multiplier. We take
$E=E^+J_0$ with $E^+/B$ totally real, soluble and Galois, disjoint from
$P_1J_0$ over $B$. By \cite[Lemma~A.2.1]{BLGGT} we impose that the
completions of $E^+$ contain those of $J_0$ at its ramified primes, so
that $E/E^+$ is unramified at the finite places. At the bad places and
above $\ell$ we trivialize locally the reduction of $V$ and of its
multiplier, including in addition $\zeta_\ell$ in each completion above
$\ell$. All these places split in $E/E^+$.

Let $\bar\mu$ be the odd residual multiplier over $E^+$. We take a
multiple $a$ of $m$ with $a>2C$ and fix the lift
\[
          \mu=\widetilde{\bar\mu}\,
                    (\eps_\ell/\omega_\ell)^{-(m-1)a},
\]
where the tilde and $\omega_\ell$ denote the Teichm\"uller lifts of
$\bar\mu$ and $\bar\eps_\ell$. The multiplier is odd, unramified away
from $\ell$ and crystalline above $\ell$. We apply
\cite[Theorem~4.4.1]{BLGGT} to $\bar V_\ell|_{G_E}$. Disjointness
guarantees $\zeta_\ell\notin E$ and cyclotomic residual irreducibility.
The initial automorphic lift is potentially diagonalizable. Indeed,
already over $B$ the factors $\rho(\varphi)$ and $V$ are crystalline in
the Fontaine--Laffaille range by the choice of $\ell$. We apply
\cite[Lemma~1.4.3(2)]{BLGGT} before restricting to the possibly
ramified field $E$. Above $\ell$ we prescribe at one place of each pair
$\bigoplus_{j=0}^{m-1}\eps_\ell^{-ja}$, and at the old bad places
unramified lifts with generic parameters congruent to one. At the
conjugate places we use the polarization. Above $\ell$ one obtains the
same weights, since $j\mapsto m-1-j$ permutes them on dualizing and
twisting by $\mu$.

We add a set $Z$ of new rational primes larger than $C$ and different
from $\ell$, totally split in the normal closure of the residual fields
and of $E(\zeta_\ell)$. At one pair per prime, at one of its places, we
prescribe successively unipotent inertia with each partition of $m$. We
repeat the partition $(m)$ at a second prime in order to have a regular
block away from any coefficient characteristic. We use special blocks
with monodromy scaled so as to reduce to zero. The residual norm is
congruent to one modulo $\ell$, so that Frobenius can be taken
congruent to the identity. At another prime of $Z$ we prescribe zero
monodromy and the inertial characters
\begin{equation}\label{asym}
                 \chi,\ \chi,\ \chi^{-2},\
                         \underbrace{1,\ldots,1}_{m-3},
                            \qquad \ord(\chi)=\ell .
\end{equation}
At the remaining places above $Z$ we prescribe no ramification. The
unramified parameters can be chosen generic with trivial reduction,
avoiding the additional relations between blocks. The chosen local
points are smooth, as are the automorphic points obtained. The types
and the partitions are preserved by \cite[Remark~3.16]{a}. Here one
uses that the two points are smooth, so that the connection is strong
in both directions. Write $S^\circ$ for the system obtained. The
corresponding automorphic representation is unramified outside $Z$. The
determinant of $S^\circ$ is the product of $\eps^{-a m(m-1)/2}$ and a
character of finite order unramified at every finite place, by the
weights and the inertial determinants. At the places above $\ell$ one
uses that a crystalline character of weight zero is unramified.

If $\rho(\varphi)|_{G_E}\otimes S^\circ$ is automorphic, the same holds
with $V|_{G_E}$ by \cite[Theorem~4.2.1]{BLGGT} at $\ell$. Both products
are regular. The system $S^\circ$ connects above $\ell$ to the
prescribed sum of characters. Potential diagonalizability is preserved
by restriction and tensor product by
\cite[\S1.4, properties (4) and (5)]{BLGGT}. The polarized reductions
coincide, are irreducible on $E(\zeta_\ell)$, and $\ell>2(2m+1)$. The
descent to $B$ is justified by the same irreducibility.

\smallskip\noindent\emph{A prime of local induction.}
Each realization of $S^\circ$ is irreducible, since at one of those two
primes the inertia acts with a single Jordan block, which excludes a
decomposition of the semisimple system. By
\cite[Proposition~5.3.2]{BLGGT} the reduction on $E(\zeta_t)$ is
irreducible in density one. We take $t$ in that set, larger than the
primes of $Z$, totally split in $E$ and large enough for the weights of
$S^\circ$ and of its product with $\rho(\varphi)$ to lie in the
Fontaine--Laffaille range.

By the argument of \cite[Theorem~5.4]{a}, only for finitely many of
these $t$ can a partition decrease on reduction. Otherwise, fix a
smaller partition that recurs infinitely often. For $t>m$ we put the
nilpotent logarithm of the residual inertia in Jordan form and lift
those same blocks to $N$. Frobenius is lifted subject to
$\Phi N\Phi^{-1}=(\Nm v)N$ for arithmetic Frobenius. The solutions are
a diagonal solution times the centralizer of $N$, which lifts by the
linear intertwining equations of the blocks and the open condition of
invertibility. We can choose a smooth point, since the lifts of a
residual solution are dense in that translate of the centralizer and
blockwise generic parameters give smooth points. The exponential
recovers the inertia. Theorem~4.4.1 of \cite{BLGGT} at $t$ with the
same multiplier and the other original local data gives forms of
bounded weight and level with the smaller partition. At $t$ we keep the
crystalline component, so $t$ does not contribute to the level. By
finiteness one and the same form recurs infinitely often. For each
unramified place the difference of the coefficients of the Frobenius
polynomials vanishes modulo infinitely many primes, hence is zero.
Multiplicity one contradicts the change of partition.

Take $d_0$ larger than the constant of \cite[Theorem~2.3]{a} in
dimension $m$ and $W_0$ larger than $C$ and the primes of $Z$. Let
$P_0$ be the normal closure over $\Q$ of the compositum of the
extensions of $E$ of degree at most $d_0$ unramified outside the primes
above rational primes $\leq W_0$, of the Hilbert class field of $E$ and
of the $\Q(\zeta_p)$ for $p\leq C$. This field is finite. We choose $t$
as above, larger than $W_0$, than $d_0$ and than the second constant of
\cite[Theorem~2.3]{a}, totally split in $P_0$, in the coefficient
fields of $S^\circ$ and $\varphi$, and in $\Q(\zeta_m)$. The
intersection of the density one conditions with these Chebotarev
conditions has positive density. The absolutely irreducible reduction
of $S^\circ_t$ is defined over $\F_t$, since the Frobenius polynomials
reduce over $\F_t$ and the Brauer group of a finite field is trivial.
By \cite[Theorem~2.1]{a},
\[
          \SL_m(\F_t)\ \subset\ \bar S^\circ_t(G_E)\
                               \subset\ \GL_m(\F_t).
\]
Indeed, there is no nontrivial normal unipotent subgroup and all
partitions occur. The unitary alternative is impossible, since
$\SU_m(\F_t)$ is perfect and has order larger than $|\SL_m(\F_t)|$ for
$m\geq4$.

We take $t$ with $|\mathrm{PSL}_m(\F_t)|>[P_0:E]$. On restriction to
$P_0(\zeta_t)$ the group $\SL_m(\F_t)$ is preserved, by simplicity
modulo the centre and perfectness, and the determinant becomes trivial.
Over $P_0$ we can choose an element whose cyclotomic value has order
$m$ modulo $t$. Its residual determinant is one, since
$m\mid a m(m-1)/2$. Multiplying by an element over $P_0(\zeta_t)$ we
can prescribe as its matrix the cycle
\[
         e_1\longmapsto e_2\longmapsto\cdots
                   \longmapsto e_m\longmapsto-e_1 .
\]
By Chebotarev we obtain a place $\mathfrak q$ of $E$ of degree one with
these data, of prime norm $q_0>t$ totally split in $P_0$, of order $m$
modulo $t$.

We apply \cite[Theorem~4.4.1]{BLGGT} once more at $t$. At
$\mathfrak q$ we choose the induction of a character of the unramified
extension of degree $m$, of order $t$ on inertia and with value $-1$ at
a uniformizer. Its reduction has the required Frobenius. At the
conjugate place we use polarization, and at the other pairs above $q_0$
we keep the unramified condition. We keep all the earlier data. The new
system $S$ satisfies (i) and (ii). At $\mathfrak q$ the inertial type
is preserved. Since Frobenius permutes its characters transitively, the
Weil parameter is determined up to unramified twist. We have not fixed
the Frobenius value of the global lift. On the other hand,
\[
              \det S=\eps^{-a m(m-1)/2}\xi
\]
with $\xi$ of finite order, unramified at every finite place. At the
old places this is checked as for $S^\circ$. At $\mathfrak q$ the
inertial determinant is trivial because
$1+q_0+\cdots+q_0^{m-1}\equiv0\pmod t$, and at the conjugate place one
applies the polarization. To go back from $S$ to $S^\circ$ with the
factor $\rho(\varphi)$ fixed one applies \cite[Theorem~4.2.1]{BLGGT} at
$t$. On $E(\zeta_t)$ the two images contain the special linear groups
in ranks $2,m$, by \cite[Corollary~2.3]{DD} and the above. The joint
image contains their product by Goursat's lemma applied to the derived
groups, since the simple quotients are not isomorphic. This gives the
necessary irreducibility. The two products are crystalline above $t$,
regular and of weights in the same Fontaine--Laffaille range. This
proves (iv).

\smallskip\noindent\emph{The images along the chain.}
Let $p$ be a prime of the chain or $p=2$, and let
$\Gamma=\bar S_p(G_E)$. In every quotient of $\Gamma$ of order at most
$d_0$ the inertia above $q_0$ is trivial, since its orders divide $t$.
The field of the quotient lies in $P_0$, since away from $q_0$ it can
only ramify above $p$ and the primes of $Z$. As $q_0$ splits there, the
image of the whole decomposition group at $\mathfrak q$ lies in the
intersection of the corresponding kernels. The inertia has distinct
characters of exponents $1,q_0,\dots,q_0^{m-1}$ modulo $t$, and
Frobenius permutes them cyclically. For the final system,
$\xi(\operatorname{Frob}_{\mathfrak q})=1$ by the splitting in the
class field, and $q_0\equiv1\pmod p$. Thus the monomial Frobenius
matrix has determinant one. Since $m$ is even, its $m$th power is
$-I_m$, equal to $I_m$ in characteristic two. In both cases we obtain a
group of type $(m,t)$ in the sense of \cite[\S2.1]{a}, which allows the
quotient by the central sign.

By \cite[Theorem~2.3]{a}, $\Gamma$ contains a classical group in its
natural representation and lies in its normalizer. The symplectic and
orthogonal cases would preserve a line of bilinear forms, by absolute
irreducibility and Schur's lemma, also in characteristic two. But
\eqref{asym} is preserved because $p\ne\ell$. Its multiset is not
stable under $x\mapsto u/x$ for any $u$. If $m\geq6$ the largest
multiplicity forces $u=1$, and if $m=4$ it forces $u=\chi^2$, which is
incompatible with the other two entries. There remain $\SL_m$ and
$\SU_m$. Their fields of definition can be forced to be arbitrarily
large for each of the finitely many $p$, since the inertia element of
order $t$ is not scalar and therefore induces an automorphism of order
$t$ of the classical group.

The index of the special group $J_p$ is prime to $p$. Indeed, if $D$
normalizes it and $\Phi$ is the linear or unitary Frobenius on $\GL_m$,
then $D^{-1}\Phi(D)$ is scalar by Schur. Multiplying $D$ by a scalar we
make it fixed by $\Phi$, by solving an equation of degree $p^j-1$ or
$p^j+1$. Both the scalars and the determinants of the fixed points have
order prime to $p$. By perfectness $J_p$ persists on restriction to the
cyclotomic kernel, and it is adequate$^+$ by \cite[Theorem~2.8]{a}.

Finally, the inertia at $\mathfrak q$ acts trivially on the first
factor and lies in $G_{E(\zeta_p)}$. On the second it acts by a
non-scalar matrix. Its commutators with $J_p$ normally generate $J_p$,
by simplicity modulo the centre and perfectness. Indeed, if all of them
were central they would give a character of $J_p$, necessarily trivial,
and the matrix would be scalar. The joint image thus contains
$1\times J_p$. The argument is valid at every coefficient prime above
$p$. This proves (iii).
\end{proof}

\section{Proof of Theorem~\ref{cond}}

For $n=1$ a twist suffices. If $\varphi$ has complex multiplication by
$D/F$, an irreducible realization of $A$ is the induction of a twist of
$r(\Pi)|_{G_D}$. The restriction is then irreducible and the two
conjugate twists are distinct. The base change of $\Pi$ is cuspidal and
automorphic induction of the twist concludes, with the normalization of
Section~\ref{large}.

In the remaining case we take the chain over $B$ and the system $S$ of
Proposition~\ref{second}. For each form $g$ of the chain we put
$A_g=\rho(g)|_{G_E}\otimes S$, including at the end of $\varphi$ the
finite twist of Section~\ref{sale}. The separation of the weights of
$S$ gives regularity. At each congruence the determinant pairings are
identified up to scalar on reduction, so the odd polarizations of the
products are compatible.

We begin with $g_0$. The extension $E(i)/E$ is quadratic by
disjointness. The realization $S_b$ remains irreducible on $E(i)$,
since its reduction contains the perfect group $J_b$ there. Its two
twists by the characters of $g_0$ are distinct, since at each embedding
they have weights $\{ja\}_{0\leq j<m}$ and $\{ja+1\}_{0\leq j<m}$ in
some order. By base change, twisting and automorphic induction we
obtain the automorphy of $A_{g_0}$.

For an edge modulo $p$, let $H_p,G_p$ be the residual images of the
factors on $G_{E(\zeta_p)}$ and $U\subset H_p\times G_p$ their joint
image. Disjointness from $M_1$ preserves $H_p$, which acts absolutely
irreducibly by Proposition~\ref{graph} or, at the ends, by the choice
of $b$. Since $1\times J_p\subset U$, the algebra of the product over
$\overline{\F}_p$ contains $1\otimes\End(\bar S_p)$ by Burnside. For
$(x,y)\in U$ it also contains
$(x\otimes y)(1\otimes y^{-1})=x\otimes 1$. Another application of
Burnside gives the absolute irreducibility of the product, even at the
CM end.

If $p\leq4m+2$, let $H_p^0=\SL_2(\F_{p^r})$ be the group of
Proposition~\ref{graph}. The projection to $H_p$ of the kernel of
$U\to G_p/J_p$ is normal of index prime to $p$. It contains $H_p^0$
because the latter is generated by elements of order $p$. Therefore $U$
contains $H_p^0\times J_p$ with index prime to $p$. The two factors and
the product have adequate$^+$ images by
\cite[Proposition~2.9 and Lemma~2.10]{a}. The kernel of the tensor
representation on the product of the groups consists of pairs of
inverse scalars and has order prime to $p$.

For $p=2$ the image of $H_p^0\times J_p$ is perfect, normal, absolutely
irreducible and of odd index. We apply Proposition~\ref{edge}. For $p$
odd, $S_p$ is crystalline above $p$ and the first factors are
potentially crystalline, since the monodromy in the graph only appears
above two and at the ends $b$ is of good reduction before the twist.
Moreover $\zeta_p\notin E$ by disjointness. We distinguish two cases.
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
\item If $p>4m+2$, both products are potentially diagonalizable by
\cite{DF}. The automorphic side realizes the residual pair, which is
irreducible on $E(\zeta_p)$. Since $p>2(2m+1)$,
\cite[Theorem~4.2.1]{BLGGT} suffices.
\item If $2<p\leq4m+2$, the first factors are automorphic over $E$ by
soluble base change and residual irreducibility. We apply \cite{DF} to
each factor and the case of \cite[Theorem~A.1]{e} stated in the
introduction.
\end{itemize}

At each step we extend the prime of the congruence to the compositum of
the coefficient fields with that of $\Sigma$. Automorphy in one
realization identifies the Frobenius polynomials at almost every place
and hence the semisimple systems in all realizations. The prescribed
polarization is recovered by multiplicity one. Thus we can change prime
without conjugating one factor in isolation. Removing the finite twist
we obtain the automorphy of $\rho(\varphi)|_{G_E}\otimes S$. We
conclude by Proposition~\ref{second}(iv).\qed

\section*{Use of artificial intelligence}

The AI systems Claude (Anthropic) and ChatGPT (OpenAI) were used in the
course of this work: in the exploration of strategies for the
congruences modulo two, in the drafting and checking of arguments, and
in the preparation of the manuscript. The authors are responsible for
the mathematical content of the paper.

\end{document}